\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Five letters suffice and are necessary for five-cut tangram avoidance},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Five letters suffice and are necessary for five-cut tangram avoidance}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{November 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the least alphabet size of an infinite word avoiding every tangram of cut number at most five is $t(5)=5$. Over four letters, length 32 already forces such a factor, and the threshold is sharp. Over five letters we give a uniform encoding of an infinite word on eleven letters. A window of length 19 decodes both its position modulo 256 and one source symbol. This bounds every possible obstruction by length 180, where an exhaustive computation on 110 ordered pairs of blocks completes the proof.
\end{abstract}

The proof uses finite computations in Python and C++, which computer-check the exact result. The verification details are given in Section~\ref{sec:replay}.

\section{The problem}
A factor is a contiguous subword. A nonempty word is a tangram if every letter occurs an even number of times. Its cut number is the minimum $k$ for which it is a concatenation of $k+1$ nonempty pieces that can be permuted into two lists with identical concatenations. Pieces retain their internal order. Write $t(k)$ for the least alphabet size supporting an infinite word with no factor of cut number at most $k$.

D\k{e}bski et al.\ introduced this parameter and proved $t(k)\le k+1$ for $k\ge4$ \cite{dg}. Ochem and Pierron proved $t(3)=t(4)=4$ and explicitly left $4\le t(5)\le6$ in their concluding remarks \cite{op}. Their four-letter construction contains the five-cut factor $012130212321$. To decide whether four letters suffice one must rule out other possible infinite words as well.
\begin{theorem}\label{main}
Every four-letter word of length 32 contains a tangram of cut number at most five. There is an infinite five-letter word avoiding all such tangrams. Consequently $t(5)=5$.
\end{theorem}

\section{A finite obstruction on four letters}
Relabel a finite word by replacing its letters, in order of first appearance, with $0,1,2,3$. This operation preserves cut witnesses in both directions. The lower certificate is a dictionary of 955 canonical factors. Each entry includes cut positions and two ordered lists of indices into the resulting pieces. For every entry the cut positions are strictly internal and increasing, there are at most five of them, the two lists together use all pieces exactly once, and the two resulting strings coincide. For example, $01|0|2|12$ yields $012$ from the first and third pieces and again from the second and fourth.

Starting with the empty word, append each already used symbol and, if available, the least unused symbol. Discard a child whenever any canonicalized suffix belongs to the checked dictionary. Every canonical word avoiding the dictionary has exactly one parent and reaches this traversal, by induction on length. Table~\ref{tab:counts} gives the complete layer sizes. In particular the computation establishes a universal obstruction even if the dictionary omits other forbidden words.
\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrrr}
\toprule
Length&0&1&2&3&4&5&6&7\\
Survivors&1&1&1&2&4&11&26&64\\
\midrule
Length&8&9&10&11&12&13&14&15\\
Survivors&128&260&410&663&728&800&448&238\\
\midrule
Length&16&17&18&19&20&21&22&23\\
Survivors&20&16&16&16&16&16&16&16\\
\midrule
Length&24--31&&32\\
Survivors&16 each&&0\\
\bottomrule
\end{tabular}
\caption{Words avoiding the certified dictionary, up to letter permutations.}\label{tab:counts}
\end{table}

For sharpness take $0102032123031213010203212303121$.
The paired-block test below, applied to all its factors, finds none with a partition into at most five pairs. Thus this word survives the original cut condition as well. The lower bound in Theorem~\ref{main} follows already from the empty layer, since every infinite word has a prefix of length 32 and every smaller alphabet embeds into a four-letter alphabet.

\section{From cuts to repeated blocks}
\begin{lemma}[Common refinement, cf.\ {\cite[Lemma 1]{dg}}]\label{pairs}
A word admitting a witness with at most $k$ cuts can be tiled by $2s$ nonempty blocks, partitioned into $s\le k$ pairs of identical blocks.
\end{lemma}
\begin{proof}
Write the two equal rearranged words on top of one another. If their presentations have $a$ and $b$ pieces, the union of their internal boundaries has at most $(a-1)+(b-1)$ elements. The common refinement therefore has $s\le a+b-1\le k$ intervals, each contributing the same block in both rows. Returning the refined pieces to their original positions gives the tiling.
\end{proof}
We use only this implication. In any such tiling with $s\le5$, a longest paired block of length $r$ satisfies $|w|\le10r$. Its copies start at a positive distance at most $|w|-r\le9r$.

\section{A synchronizing code over five letters}
By Dejean's theorem on eleven letters \cite{mo,dg}, there is an infinite source word $D$ such that equal length-$t$ factors at distinct starts have start distance at least $10t$. Indeed a smaller distance $d$ produces a factor of period $d$ and exponent $(d+t)/d>11/10$. One may pass from arbitrarily long finite words to an infinite one by choosing, at each step, a one-letter extension admitting arbitrarily long continuations. Consecutive letters of $D$ are distinct.

Let $h(i)=C_i$ for the eleven length-256 words in the appendix. Positions and offsets begin at zero. We use the following two finite properties.
\begin{enumerate}
\item In every $C_a C_b$ with $a\ne b$, label each 19-letter window starting at offset $u\in\{0,\ldots,255\}$ by
\[
 (u,a)\quad\text{if }u<250,\qquad (u,b)\quad\text{if }u\ge250.
\]
Equal window strings have equal labels.
\item No factor of length at most 180 in any such $C_a C_b$ can be tiled by at most five pairs of equal blocks.
\end{enumerate}
Section~\ref{sec:replay} gives the exhaustive checks. The first property concerns all seams between unequal source letters, including those at which the decoded letter lies to the right of the seam.

\begin{lemma}\label{transfer}
If a factor of length $r\ge19$ occurs twice in $h(D)$, the distance between its starts is greater than $9r$.
\end{lemma}
\begin{proof}
Sample a 19-letter window at relative offsets $0,256,\ldots,256(t-1)$ inside each copy, where $t=1+\lfloor(r-19)/256\rfloor$. The first pair of windows has the same label, hence the two occurrences have the same phase. Their start distance is $256d$ with $d>0$. All sampled windows in either occurrence share that phase. They therefore decode consecutive source letters, always choosing the block at the start of the window or always choosing its successor. Corresponding labels agree. The two decoded length-$t$ factors in $D$ start $d$ letters apart, so $d\ge10t$. Since $r\le256t+18$ and $t\ge1$,
\[
  9r\le2304t+162<2560t\le256d .
\]
\end{proof}
\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
If a factor admits five or fewer cuts, take a longest block in the paired tiling of Lemma~\ref{pairs}. Its copies start at distance at most $9r$, so Lemma~\ref{transfer} gives $r\le18$. The whole factor has length at most 180. It fits within two consecutive blocks because $180<256$. Their letters in $D$ differ, so the second finite property excludes this factor. Thus $h(D)$ gives the required infinite word.
\end{proof}

\section{Replaying the finite checks}\label{sec:replay}
For the window test, enumerate all $11\cdot10\cdot256=28160$ occurrences and use the window string as a dictionary key. Store its first label and compare all later labels. For the tiling test, enumerate every interval of length at most 180 in each of the 110 concatenations. Intervals with odd letter multiplicity can be skipped. The following recursion suffices on all remaining intervals.
\begin{enumerate}
\item Maintain the sorted list of uncovered intervals and the remaining pair budget $k$, initially five. Accept an empty remainder. Reject a nonempty one when $k=0$.
\item Let $p$ be the first uncovered position. For each length $j\ge1$ and position $q\ge p+j$, try the intervals $[p,p+j)$ and $[q,q+j)$ if each is entirely uncovered and their strings are equal.
\item Remove the two intervals and recur with $k-1$. Accept if any recursive call accepts.
\end{enumerate}
In every feasible tiling the leftmost uncovered position begins some tile, and its mate occurs later. This proves completeness by induction on the budget. For speed the implementation precomputes longest common prefixes and the greatest length $M$ of any two disjoint equal substrings in the tested factor. A remainder of size $m$ needs $m\le2kM$. At its first tile one can begin with $j\ge m/2-(k-1)M$. A remainder with more than $2k$ connected components cannot be covered. These tests only prune impossible branches.

The repository contains the literal codewords, the cut dictionary, replay programs, and generators \cite{artifact}. An independent upper checker scans left to right, at each boundary opening a pair of a chosen length or closing an open pair by matching its stored string. Both implementations reject all 243,389 parity-even factor occurrences tested across the 110 joins. The independent decoder also checks every fixed phase label directly.

The generator for the lower dictionary searches for paired tilings, then converts each retained obstruction into a direct witness. Its search heuristics play no role in the lower certificate replay. Likewise the upper replay starts from the printed codebook and has no randomness.
\paragraph{An elementary source.}
Appending the six images at the end of the appendix gives a seventeen-letter source alphabet with the same width-19 decoder and the same phase rule. The local check passes on all $17\cdot16=272$ joins through length 180. In this version an elementary counting argument supplies the infinite source. Let $a_n$ count words on seventeen letters in which equal nonempty length-$t$ factors have starts at least $10t$ apart. Set $a_0=1$. A newly forbidden repetition in a one-letter extension ends in a suffix of length $t$. For $t=1$ there are at most nine forbidden final symbols. For $t\ge2$ the length-$(t-1)$ prefixes of both copies already lie in the safe prefix, so their distance $d$ satisfies $10(t-1)\le d<10t$. For each of these ten distances the prefix obtained by deleting the last $t$ letters determines the suffix, since $d\ge t$. Counting bad extensions gives
\[
 a_n\ge8a_{n-1}-10\sum_{j=0}^{n-2} a_j.
\]
Inductively $a_n\ge4a_{n-1}$, since the preceding inequalities give $3\sum_{j=0}^{n-2}a_j\le a_{n-1}$ by telescoping. The tree of admissible words therefore has an infinite branch. Applying the same sampling proof establishes the upper bound independently of Dejean's theorem.

\paragraph{Formal verification.}
The repository includes Lean 4.19.0 files for the exact infinite-word statement over finite alphabets; the final Lean build and axiom check of that statement have not been completed. The exact result is computer-checked by the finite computations described above. The Lean lower proof is written to verify the direct witnesses and every branch of the obstruction tree. Its upper proof uses the seventeen printed images, the elementary source theorem, and the common refinement of an arbitrary cut witness. The final theorem constructs an avoiding word on five letters and excludes every alphabet of smaller cardinality. A separate theorem checks the length-31 example.

The following explains how the Lean files are designed to check the local computation economically. After factoring out repeated checks within a single codeword, there are 14,514 parity-eligible internal intervals and 137,319 crossing intervals. Equal 12-letter windows determine $\lfloor(u+1)/2\rfloor$, where $u$ is the start phase. Matching disjoint windows would have start distance congruent to $0$ or $\pm1$ modulo 256. In a length-180 factor that distance lies between 12 and 168. Thus a repeatable piece in such a factor has length at most eleven.

To exclude many intervals at once, take a family of factors contained in an outer interval and containing a common inner interval. Start a cursor at the left end of the inner interval. In any paired tiling, the suffix of the current piece starting at the cursor has a disjoint mate. An upper bound on the length of every such match therefore permits the cursor to reach at least one new piece endpoint. If ten advances still fall short of the right end of the inner interval, no member of the family admits a tiling. Match masks or the bound eleven certify each advance. The Lean files are designed so that the kernel would check 6,563 such families and verify that the interval lists route every remaining occurrence to a residual factor. There are 241 residual occurrences representing 179 distinct words. For each residual word the certificate gives an integer weight at each position and a positive scale $D$. For every possible pair of disjoint equal blocks the sum of the weights on the pair is at most $D$, while the total weight exceeds $5D$. Summing over any putative tiling proves the contradiction. Linear programming found the weights, and the replay checks the integer inequalities at every matching length, including for signed weights. Generators propose the data. The Lean files are written so that the kernel would check the memberships, exclusions and infinite-word argument; that build has not been completed \cite{artifact}.

\clearpage\appendix
\section{The codewords}
Read each group of four lines as a single word. The eleven-letter construction uses $C_0$ through $C_{10}$. The elementary construction also uses $C_{11}$ through $C_{16}$.\par\medskip
\begingroup\small
\noindent $C_{0}$\nopagebreak
\begin{verbatim}
0123402130120410213104302340431324204323104320212042430201040304
2140412312420210320401323130312420321232412132120124021310201023
4142010431303243034102413141214314024101410243412101420324201404
3101213410142410130214121021310410240140230141202142134102040324
\end{verbatim}
\noindent $C_{1}$\nopagebreak
\begin{verbatim}
0123402142404243024124231243012423040121014010312421301341231034
3234124342404241423240434231040130323013432132024303230312324323
0131432314043404204014024230214201020413230324203140342013401040
2134201234134301340213142310432431432434031230204020310124313231
\end{verbatim}
\noindent $C_{2}$\nopagebreak
\begin{verbatim}
0123402140143132310121410123130132041403042310203201241014341204
2021024134140141312431301324132032143240314202141324143104010431
4124104032402421404241310434132303102412314240104030212032341423
0123214123201314243141210304201024031232032134313213031214323132
\end{verbatim}
\noindent $C_{3}$\nopagebreak
\begin{verbatim}
0123402102430320342124320241321401202304024142024143010424041203
4232023410234240431402320401340241420302034320143032401310201402
3031030432021421312401434241040342304321043101321204142140320401
0431402134123210423101321314130420403214324030401213104102043242
\end{verbatim}
\noindent $C_{4}$\nopagebreak
\begin{verbatim}
0123402102420243202102432310214342124303412401031024012101423424
0242142031202401321303130420431401023031034032341040241301341032
1403401034021343020402143042021240103424021232031403404103421431
0140240301303210410314202421013421232402012420131423430321424342
\end{verbatim}
\noindent $C_{5}$\nopagebreak
\begin{verbatim}
0123402141043010240434130210131024232120434132140343140323014130
2014304212404234013101401214041232101243202312034020434201432042
4342404120243210302031424324043143034214131410414342140124134101
4102414303130240213202131243121302312302040302313420102014320412
\end{verbatim}
\clearpage
\noindent $C_{6}$\nopagebreak
\begin{verbatim}
0123402101410231204101342124231410143020131013431214043401420130
3413121310124120312104241321242013423213242041230324021340413120
4121013024043413403414214014123121021312420141324020102302102042
0143421014124143040140434243401343123103141303421243204132143141
\end{verbatim}
\noindent $C_{7}$\nopagebreak
\begin{verbatim}
0123402103104123121021321240131410240104031014123130341324310430
2420132143121012434201430230313201420123120121412342412404131014
1203421314130234241424320402142402301042414201241432143130414213
4302143213203040314342103010321043230132423123431031242342103042
\end{verbatim}
\noindent $C_{8}$\nopagebreak
\begin{verbatim}
0123402141013412140141241431201040210340313020301034020103414012
1302412101230121012341032314243041230240201423141041320343241314
0231423210313431303141210301413032043020140340423040123420234103
2430234212342021413142404231230403041043421404310141012101310242
\end{verbatim}
\noindent $C_{9}$\nopagebreak
\begin{verbatim}
0123402142402414321424012413123130414320340130324314301342010343
0131410434213234030201323412101240320312041302303431021310430320
3014302423424132420243213432434023142131213043414342341304030120
1314121302143141234313031241231421030230123024342103040120104131
\end{verbatim}
\noindent $C_{10}$\nopagebreak
\begin{verbatim}
0123402140431202430421323421041340210304310131234203421030143124
0102043421232023420232130324010204030424301242320234232021030432
3023240124323042314202304032301231423121023143423024143420232401
3402324312024034241423040241401324231324201412430132341014103042
\end{verbatim}
\clearpage
\noindent\textbf{Additional images for the elementary construction}\par\medskip
\noindent $C_{11}$\nopagebreak
\begin{verbatim}
0123402101321434041312031404302340320132343230234241024340342321
3403240430423120231214204243240242140343203403013430432341240131
0230420230410234043140424041034030243021234232132302402010432414
0241014324214012321020401424101304013123410424031214042140204342
\end{verbatim}
\noindent $C_{12}$\nopagebreak
\begin{verbatim}
0123402141014204132120420212320420142040321012420234130424321230
1314020301432434123201240312303412023102302432410412321014010243
0132124324102314204010431042412402123101402313203414014323143013
1412434202342321424301312410201321201232403231202402132023130242
\end{verbatim}
\noindent $C_{13}$\nopagebreak
\begin{verbatim}
0123402141321241020102413021013102340201204213124201032434031204
3130132134140131423103124304140434021341041430212432132340423430
1241323132031342320121310341023201032421012320213032042324014034
3240414341041324323120124121301420102013041424132013123104243141
\end{verbatim}
\noindent $C_{14}$\nopagebreak
\begin{verbatim}
0123402140424342120432314243242010423202341434201312134042314203
2310304130342142302130314023210124030424101301432010241234104131
4210314104143101421324212420123432123012014202431042041420421340
1042404321412130313231304031302132141230343103132031303142321241
\end{verbatim}
\noindent $C_{15}$\nopagebreak
\begin{verbatim}
0123402104143101410120401032143132041213424042124231042413242104
0230204102314124014342434143202321304010214303413123034132342032
1431210130241403134312012324214201340214204312131430343231342303
2102434240312414342040313042131040123204320103141204131423403432
\end{verbatim}
\noindent $C_{16}$\nopagebreak
\begin{verbatim}
0123402142434132023414201041031204030402430341312102320102432010
3102413201401302301423420320104212321242310324121302042301213104
1013010231013142120214032010241304143212402301403423401202310432
0424120424342410214341243204241321012134130232402410242312013432
\end{verbatim}
\endgroup
\end{document}